\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=25mm,top=23mm,bottom=23mm,headheight=14pt,headsep=12pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{fancyhdr,needspace,etoolbox}
\usepackage[unicode,hidelinks,bookmarksnumbered,bookmarksdepth=1]{hyperref}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{braceleftBigg}{007B}
  \pdfglyphtounicode{vextendsingle}{007C}
  \pdfglyphtounicode{vextenddouble}{2016}
  \pdfglyphtounicode{hatwider}{0302}
  \pdfglyphtounicode{tildewide}{0303}
  \pdfglyphtounicode{radicalbig}{221A}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
\fi
\hypersetup{
  pdftitle={Sobolev boundary regularity of bounded realizations of Teichm\"uller space},
  pdfauthor={Kefeng Liu and Liangdi Zhang},
  pdfsubject={Sobolev boundary regularity, cotangent geometry and the squeezing function},
  pdfkeywords={Teichm\"uller space, Bers embedding, Sobolev spaces, boundary regularity, Levi form, Kobayashi metric, squeezing function}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\Cplx}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathbb D}
\newcommand{\B}{\mathbb B}
\newcommand{\T}{\mathcal T}
\newcommand{\ddc}{dd^c}
\newcommand{\db}{\bar\partial}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\avg}{\operatorname{avg}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\topic}[1]{\par\addvspace{.8\baselineskip}\Needspace*{5.5\baselineskip}%
  \noindent\textbf{#1}\par\nobreak\smallskip\noindent\ignorespaces}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
 {-2.7ex \@plus -.6ex \@minus -.3ex}{1.3ex \@plus .2ex}%
 {\centering\normalfont\large\scshape}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\enspace}
\AtBeginEnvironment{proof}{\@beginparpenalty\@M}
\newcommand{\staywithproof}{\@endparpenalty\@M\interlinepenalty\@M\postdisplaypenalty\@M}
\AtBeginEnvironment{lemma}{\staywithproof}
\AtBeginEnvironment{proposition}{\staywithproof}
\makeatother
\pretocmd{\section}{\par\Needspace{6\baselineskip}}{}{}
\AtBeginEnvironment{theorem}{\par\Needspace{3.1\baselineskip}}
\AtBeginEnvironment{lemma}{\par\Needspace{4.4\baselineskip}}
\AtBeginEnvironment{proposition}{\par\Needspace{4.2\baselineskip}}
\AtBeginEnvironment{corollary}{\par\Needspace{4.2\baselineskip}}
\AtBeginDocument{%
 \setlength{\abovedisplayskip}{8.4pt plus 2.5pt minus 3pt}%
 \setlength{\belowdisplayskip}{8.4pt plus 2.5pt minus 3pt}%
 \setlength{\abovedisplayshortskip}{2pt plus 2pt}%
 \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}}
\title{Sobolev boundary regularity of bounded\\
realizations of Teichm\"uller space}
\author{Kefeng Liu and Liangdi Zhang}
\date{}
\begin{document}
\thispagestyle{plain}
\begin{center}
\makeatletter
{\Large\bfseries\@title\par}
\medskip
{\large\scshape\@author\par}
\makeatother
\end{center}

\begin{abstract}
Let $D\subset\Cplx^n$, $n\ge2$, be a bounded realization of a
Teichm\"uller space or one of its complete totally geodesic
complex submanifolds. No open piece of $\partial D$ is a
Lipschitz graph in $W^{2,n}_{\loc}$. For each topological type,
the complex Banach--Mazur distances from Teichm\"uller cotangent
two-planes to $\ell_2^2$ are uniformly bounded away from one.
On the whole Teichm\"uller space the squeezing function
is of order $n^{-1/2}$, with absolute constants.
\end{abstract}

{\small\noindent\textit{2020 Mathematics Subject Classification.}
Primary 32G15. Secondary 32F45, 32V15, 46E35, 30F60.\par
\par}

\section{Introduction}

The Bers embedding theorem~\cite[correction, p.~465]{BersEmbed}
realizes the Teichm\"uller space $\T=\T_{g,p}$ of a surface of
genus $g$ with $p$ punctures as a bounded domain. For a Bers slice, the boundary can be studied
through limits of quasi-Fuchsian groups~\cite[\S3.2]{GSurvey}.
We are interested in restrictions on boundary regularity that
hold for every bounded realization of $\T$.

For closed surfaces of genus at least two, Yau~\cite[p.~328]{Yau}
observed that no bounded realization has smooth boundary.
Gupta and Seshadri~\cite[Theorem~1.2]{GS} and
Zimmer~\cite[Corollary~1.5]{Zimmer} excluded $C^2$ boundaries,
and Pu and Wang~\cite[Theorem~1.11]{PW} excluded piecewise $C^2$
boundaries. These results concern the boundary as a whole.
They leave open how smooth it can be near a single point.

One approach to the local problem uses convexity.
For closed surfaces, Gupta and Seshadri~\cite[Theorem~1.1 and
Conjecture~2]{GS} ruled out locally strictly convex points and
conjectured that no boundary point is locally convex.
Liu and Wang~\cite[p.~867]{LW} excluded local log-type convexity.
Pu and Wang~\cite[Theorem~1.15]{PW} ruled out local convexifiability
at a local holomorphic peak point. In complex dimension at least
two, Liu, Pu and
Wang~\cite[Theorem~1.4]{LPW} excluded locally convex $C^2$ patches.
Kuai, Liu, Pu and Wang~\cite[Theorem~1]{KLPW} settled the conjecture
in these dimensions, including punctured surfaces.

A smooth patch, however, need not contain a locally convex point.
Without assuming convexity, we ruled out $C^{1,1}$ patches
in complex dimension at least two and $C^1$ patches in dimension
two~\cite[Theorem~1.1]{LZ}. For a graph, $C^{1,1}$ regularity
amounts to local essential boundedness of its weak Hessian.
We ask whether local integrability of the Hessian to a finite
power already precludes a boundary patch.

We treat $\T$ and its totally geodesic submanifolds together.
Let $S\subset\T$ be a connected complex submanifold, complete
and totally geodesic for the Teichm\"uller metric. We allow
$S=\T$. Liu and Pu~\cite[Corollaries~1.4 and~1.6]{LP} proved
that $S$ admits a bounded realization and, in complex dimension
at least two, that no such realization has a locally convex
boundary point.

Let $n=\dim_\Cplx S$ and let $D\subset\Cplx^n$ be a bounded domain
biholomorphic to $S$. In local holomorphic coordinates we write
\begin{equation}\label{graph}
  D=\{y>h(z,x)\},\qquad z\in\Cplx^{n-1},\quad w=x+\ii y .
\end{equation}
We take weak derivatives in the $2n-1$ real variables $(z,x)$.

\begin{theorem}\label{main}
Let $n\ge2$. No nonempty open piece of $\partial D$ is a
Lipschitz graph \eqref{graph} with $h\in W^{2,n}_{\loc}$.
\end{theorem}

The exponent $n$ is the endpoint of our estimates.
Theorem~\ref{main} recovers the $C^{1,1}$ case of
\cite[Theorem~1.1 and Corollary~1.3]{LZ} and also covers
graphs with no $C^1$ patch.

For example, let $(s_j)$ be dense in the unit ball
of $\R^{2n-1}$. The Lipschitz function
\[
             h(s)=\sum_{j\ge1}2^{-j}|s-s_j|
\]
belongs to $W^{2,n}$ there. The weak Hessian of $|s-s_j|$ is bounded
by $C/|s-s_j|$, uniformly in $L^n$ since $n<2n-1$. Convexity gives
$h(s_j+t)+h(s_j-t)-2h(s_j)\ge2^{1-j}|t|$, so $h$ is
nondifferentiable at every $s_j$.

Conversely, a $C^1$ graph need not belong to $W^{2,n}_{\loc}$.
Thus Theorem~\ref{main} leaves open the $C^1$ boundary question
raised in~\cite[p.~2]{LZ} for $n\ge3$.

On a $C^1$ boundary patch, we excluded points with a second-order
expansion and positive definite Levi form~\cite[Corollary~3.5]{LZ}.
The next result requires an expansion only at the given point.

\begin{theorem}\label{peak}
Let $n\ge2$ and $q\in\partial D$. Suppose that $D$ is given
near $q$ by $\rho<0$, where
\begin{equation}\label{jetdef}
   \rho(q+s)=\ell(s)+Q(s)+o(|s|^2)
\end{equation}
for a nonzero real linear form $\ell$ and a real quadratic form $Q$.
On $\ker\ell\cap\ii\ker\ell$ let $H_q(v)=\tfrac12(Q(v)+Q(\ii v))$
be the Hermitian part of $Q$. Then
\[
              H_q\ge0,\qquad \operatorname{rank}_{\Cplx}H_q\le n-2.
\]
In particular, $H_q=0$ when $n=2$.
\end{theorem}

For a Lipschitz $W^{2,n}_{\loc}$ graph, $\rho=h-y$ admits
\eqref{jetdef} almost everywhere, and $H_q$ is its Levi form.
Our extension of~\cite[Proposition~4.4]{LZ} shows that on such a
patch of $\partial D$ the Levi form would be positive definite
on a set of positive surface measure in every open subpatch.
This contradicts the rank bound in Theorem~\ref{peak}.

The obstruction in Theorem~\ref{main} also restricts the regularity
of transverse sections. The direction matters even for elementary
examples. If $h$ depends only on $\re z_1$, every section
$z_1=\zeta$ is flat.

Fix a Lipschitz chart \eqref{graph} on $U\subset\Cplx^{n-1}\times\R$.
For a nonzero complex linear form $a$ on $\Cplx^{n-1}$ set
\[
 U_a=\{a(z):(z,x)\in U\},\qquad
 U_{a,\zeta}=\{(z,x)\in U:a(z)=\zeta\}.
\]
Proportional forms define the same direction $[a]$. A set is
residual if its complement is a countable union of nowhere dense sets.

For $n\ge3$, our earlier $C^2$ obstruction holds for residual
parameters in every direction~\cite[Theorem~1.2 and
Corollary~1.3]{LZ}. Here the exponent remains $n$ on the
$(n-1)$-dimensional sections, with countably many possible
exceptional directions.

\begin{corollary}\label{generic}
Let $n\ge3$. For all but countably many directions $[a]$, there
is a residual set of $\zeta\in U_a$ such that $h|_{U_{a,\zeta}}$
belongs to $W^{2,n}_{\loc}$ on no nonempty relatively open set.
In particular, these sections have no $C^{1,1}$ patch.
\end{corollary}

If $H_q$ were positive definite, the Kobayashi norms along a
sequence tending to $q$ would converge, after rescaling, to a
Euclidean norm. We rule this out using the dual norms. At $X\in\T$
the cotangent space $Q(X)$ consists of integrable holomorphic
quadratic differentials with norm $\|u\|_1=\int_X|u|$.

Liu and Pu~\cite[Lemma~7.3]{LP} studied linear isometries between
cotangent planes of totally geodesic surfaces. We show that all
complex two-planes in $Q(X)$ stay uniformly separated from the
Euclidean plane as $X$ varies in $\T_{g,p}$.

Write $\ell_2^k=(\Cplx^k,|\cdot|)$. For complex normed spaces of
the same finite dimension, let
\[
 d_{\mathrm{BM},\Cplx}(E,F)=\inf_J\|J\|\,\|J^{-1}\|,
\]
where $J:E\to F$ ranges over complex linear isomorphisms.

\begin{theorem}\label{planes}
Fix $(g,p)$ with $3g-3+p\ge2$. There exists $\delta_{g,p}>0$
such that
\begin{equation}\label{gap}
          d_{\mathrm{BM},\Cplx}(E,\ell_2^2)\ge1+\delta_{g,p}
\end{equation}
for every $X\in\T_{g,p}$ and every complex two-plane $E\subset Q(X)$.
\end{theorem}

Antonakoudis~\cite[Theorem~1.1]{Anton} ruled out holomorphic
Kobayashi isometric immersions of the unit ball $\B^n$ into $\T$
for $n\ge2$. Theorem~\ref{planes} bounds the squeezing function
of $D$ uniformly away from one. Recall that $s_D(x)$ is the
supremum of all $r$ for which a holomorphic embedding
$f:D\to\B^n$ satisfies $f(x)=0$ and $r\B^n\subset f(D)$
\cite[Definition~1.1]{DGZ}.

For the whole Teichm\"uller space, Yeung~\cite[Proposition~1(d)]{Yeung}
obtained a positive lower bound uniform in $x$. We determine
the order of $s_D$ as the dimension grows.

\begin{corollary}\label{sqbound}
Let $D$ be as in Theorem~\ref{main}. For every $x\in D$,
\[
 s_D(x)\le
 \min\left\{\frac{1}{1+\delta_{g,p}},\,\frac{6}{\sqrt{\pi n}}\right\}.
\]
If $S=\T$, then $s_D(x)\ge 1/(3\sqrt n)$.
\end{corollary}

Section~\ref{sec:trace} establishes a boundary identity in Levi
null directions. The scaling estimates in Section~\ref{sec:scale}
lead to the Levi rank theorem in Section~\ref{sec:levi}.
In Section~\ref{sec:proofs} we use Theorem~\ref{planes} to prove
Theorems~\ref{main} and~\ref{peak}, then deduce
Corollary~\ref{generic} from Theorem~\ref{main}.
Section~\ref{sec:geometry} proves Theorem~\ref{planes} and
the squeezing estimates in Corollary~\ref{sqbound}.

\section{Boundary values in Levi null directions}\label{sec:trace}

Suppose the Levi form is degenerate almost everywhere on a
Sobolev boundary patch. We derive a distributional identity
for the boundary values of Bers coordinates in the null directions.

Let $M$ be a Lipschitz boundary graph \eqref{graph} of a domain
$\Omega\subset\Cplx^m$, $m\ge2$, with $h\in W^{2,m}_{\loc}$.
We say that a holomorphic map $G:\Omega\to\T$ satisfies the
escape condition along $M$ if $G(a)$ leaves every compact
subset of $\T$ as $a\in\Omega$ approaches any point of $M$.

Fix $P\in\T$ and set $N=\dim_\Cplx\T$. The Bers embedding
$B_P$ gives uniform squeezing~\cite[Proposition~1(d)]{Yeung}.
With the normalization of~\cite[(2.2)--(2.6)]{LZ},
\begin{equation}\label{bers}
 B_P(P)=0,\qquad c\B^N\subset B_P(\T)\subset\B^N,\qquad c=1/(3N).
\end{equation}
Assume $G$ satisfies the escape condition and set $F=B_P\circ G$.
Undoing the linear normalization in \eqref{bers} recovers the
Schwarzian from $F(a)$. Its normalized developing map has the expansion
\[
      \zeta+\sum_{j\ge1}b_j(a)\zeta^{-j},\qquad |\zeta|>1 .
\]
The $b_j$ are holomorphic. For $q\in M$ put $q_t=q+\ii t e_w$,
where $e_w$ is the last coordinate vector. The area
theorem~\cite[p.~250]{Hubbard} and the boundary value
lemma~\cite[Lemma~2.2 and (2.9)]{LZ} give
\begin{equation}\label{area}
 \sum_{j\ge1}j|b_j(a)|^2\le1,\qquad
 F(q_t)\to F^*(q),\qquad \sum_{j\ge1}j|b_j^*(q)|^2=1 .
\end{equation}
The last two assertions hold for almost every $q$ at fixed $P$.
The $b_j^*$ are vertical limits, since $b_j$ is polynomial in
the Laurent coefficients of the Schwarzian.

Set $\rho=h-y$ and $d^c=\ii(\db-\partial)/2$. On $M$ write
\[
 \theta=\frac{2d^c\rho|_M}{1+h_x^2}
       =dx+\frac{h_x\,d_z h-d_z h\circ J}{1+h_x^2},
 \qquad \beta=\frac{\ii}{2}\sum_{j=1}^{m-1}dz_j\wedge d\bar z_j .
\]
Here $J$ is multiplication by $\ii$, and $d_z$ acts in the real
$z$ variables. Projection onto $z$ identifies $\ker\theta$ with
$\Cplx^{m-1}$, inducing a metric and a complex structure $J_M$.
Set $J_M\partial_x=0$. Below $d$ acts in $(z,x)$.

By the Sobolev chain rule, $d\theta(v,J_Mv)$ on $\ker\theta$
is a positive multiple of the Levi form almost everywhere.
For the rest of this section assume that the Levi form is
semipositive of rank at most $r\le m-2$ almost everywhere. Put
\begin{equation}\label{T}
  T=\theta\wedge(d\theta)^r\wedge\beta^{m-2-r},\qquad
  \alpha=\partial_x\theta=\iota_{\partial_x}d\theta .
\end{equation}
Since $\theta(\partial_x)=1$, the form
$d\theta-\theta\wedge\alpha$ annihilates $\partial_x$ and has
real rank at most $2r$. Its $(r+1)$-st power vanishes, so
\begin{equation}\label{dT}
 dT=(d\theta)^{r+1}\wedge\beta^{m-2-r}=-(r+1)\alpha\wedge T .
\end{equation}
The distributional product rule follows by smoothing
$\theta\in W^{1,m}_{\loc}\cap L^\infty_{\loc}$, since $r+1<m$.

At rank $r$ diagonalize the Levi form in a unitary frame
$(e_j,J_Me_j)$ of $\ker\theta$. Count each positive Hermitian
eigenvalue $\lambda_j=d\theta(e_j,J_Me_j)$ once. Set
\[
 \mu=\prod_{j=1}^r\lambda_j,\qquad
 d\sigma=\mu\,\theta\wedge\beta^{m-1}.
\]
Use the orientation of $\theta\wedge\beta^{m-1}$. The empty
product is one, and $\mu=0$ at lower rank.
The weighted estimate replacing the uniform bound
in~\cite[Lemma~4.1]{LZ} is
\[
 \mu|\alpha|^2\le C|d\theta|^{r+2},\qquad
 r+2\le m,\qquad \alpha\in L^2_{\loc}(d\sigma).
\]

Let $D_0$ denote the differential restricted to the Levi null
space. A subscript $t$ denotes pullback by $q\mapsto q_t$.
For $0<t<1$ set
\[
 A=(\sqrt j\,b_j)_{1\le j\le\lfloor1/t\rfloor},
 \qquad u=|A|^2 .
\]
For fixed $P$ and almost every $q$, \eqref{area} gives
\[
   \sum_{j=1}^k j|b_j^*(q)|^2\le\liminf_{t\downarrow0}u_t(q)
        \le\limsup_{t\downarrow0}u_t(q)\le1
        \qquad(k\ge1).
\]
Letting $k\to\infty$ gives $u_t\to1$ almost everywhere.

\begin{lemma}\label{energy}
For each real smooth cutoff $\chi$ compactly supported in the chart,
\[
           E_t=\int\chi^2|D_0 A_t|^2\,d\sigma\longrightarrow0 .
\]
\end{lemma}
\begin{proof}
At rank $r$, $(d\theta)^r$ in $T$ uses the positive directions
and $\beta^{m-2-r}$ leaves one null line at a time. At lower rank
$T=0$. Since $\ddc u=\ii\sum_j\partial A_j\wedge\overline{\partial A_j}$
and $|A|\le1$, for every one-form $\phi$ we have
\begin{equation}\label{diag}
 \begin{aligned}
   (\ddc u)_t\wedge T &= c_{m,r}|D_0 A_t|^2\,d\sigma ,\\
   |du_t\wedge\phi\wedge T|+|(d^cu)_t\wedge\phi\wedge T|
      &\le C |D_0A_t|\,|\phi|\,d\sigma .
 \end{aligned}
\end{equation}
Here $c_{m,r}>0$ and $C$ are independent of $t$.
Stokes' formula and \eqref{dT} give
\begin{equation}\label{stokes}
 c_{m,r}E_t=\int(d^cu)_t\wedge
        \big(2\chi\,d\chi-(r+1)\chi^2\alpha\big)\wedge T .
\end{equation}
At fixed $t$, mollify $h$ with a common Lipschitz bound.
The translated support stays in $\Omega$. Pass to the limit
in Stokes' formula by $W^{2,m}$ approximation before using
\eqref{dT}.

By \eqref{diag} and Cauchy--Schwarz,
\[
 E_t^{1/2}\le C\big(\|d\chi\|_{L^2(d\sigma)}
                         +\|\chi\alpha\|_{L^2(d\sigma)}\big).
\]
For any smooth compactly supported $\phi$,
\[
 \int du_t\wedge\phi\wedge T
       =-\int(u_t-1)d(\phi\wedge T)\longrightarrow0
\]
by dominated convergence. Taking a cutoff equal to one near a
compact set $K$, we use \eqref{diag} and the energy bound to
extend this limit by density to $L^2(d\sigma)$ one-forms supported
in $K$.

On the null lines,
\[
 (d^cu)_t\wedge\phi\wedge T
       =\tfrac12 du_t\wedge(\phi\circ J_M)\wedge T .
\]
For $\phi=2\chi\,d\chi-(r+1)\chi^2\alpha$ we have
$\phi\circ J_M\in L^2(d\sigma)$. Applying the limit to
\eqref{stokes} gives $E_t\to0$.
\end{proof}

\begin{proposition}\label{tr}
For each component $f$ of $F$, its vertical trace $f^*$ satisfies
\begin{equation}\label{trace}
                      d(f^*T)=f^*dT
\end{equation}
in distributions on $M$, with $f^*$ acting by scalar multiplication.
\end{proposition}
\begin{proof}
On the finite-dimensional space of Schwarzians the Laurent
truncations have nested kernels with zero intersection.
Thus $f$ is a linear combination of finitely many coefficients,
each a polynomial in finitely many bounded $b_j$. For small $t$,
\[
     |D_0 f_t|\le C_P|D_0 A_t|,\qquad
     |df_t\wedge T|\le C\mu|D_0f_t|
\]
by the chain rule and \eqref{diag}. For $K$ compact take
$\chi=1$ on $K$. Lemma~\ref{energy} gives
\[
 \|df_t\wedge T\|_{L^1(K)}
       \le C_P\,\sigma(K)^{1/2}E_t^{1/2}\longrightarrow0 .
\]
Since $|f_t|\le1$ and $f_t\to f^*$ almost everywhere, passing
to the distributional limit in $d(f_tT)=df_t\wedge T+f_t\,dT$
gives \eqref{trace}.
\end{proof}

\section{Scaling a Sobolev graph}\label{sec:scale}

We retain the escape condition of Section~\ref{sec:trace} and
drop the rank assumption. To rescale at almost every point of
$M$, we replace the uniform Hessian bound in~\cite[Lemma~4.2]{LZ}
by estimates on shrinking boxes.

In $2m-1$ real variables let $u$ be the continuous representative
of a $W^{2,p}_{\loc}$ function, $p>(2m-1)/2$. At each
differentiability point $q$ and for small $\delta$,
\begin{equation}\label{peano}
 |u(q+\delta)-u(q)-Du(q)\delta|
 \le C|\delta|^2\sup_{0<s\le2|\delta|}
                 \big(\avg_{B_s(q)}|D^2u|^p\big)^{1/p}.
\end{equation}
Here $\avg$ denotes the integral mean. We may assume the
supremum $K$ is finite. Let $a_s$ be affine with the same
mean and mean gradient as $u$ on $B_s(q)$. Poincar\'e's inequality
and Sobolev embedding~\cite[Chapter~4]{AF} give
\[
 \begin{aligned}
 \|u-a_s\|_{L^\infty(B_s(q))}&\le Cs^2K,\\
 |a_s(q)-a_{s/2}(q)|+s|Da_s-Da_{s/2}|&\le Cs^2K .
 \end{aligned}
\]
The second line follows by comparison on $B_{s/2}(q)$. Summing
over dyadic radii from $2|\delta|$ down to zero gives
\eqref{peano}, since $a_s$ converges to the affine Taylor
polynomial at $q$.

\begin{lemma}\label{jetlemma}
Let $G:\Omega\to\T$ be holomorphic and suppose that $G(a)$ leaves
every compact subset of $\T$ as $a\to q\in\partial\Omega$.
If $\Omega$ is given near $q$ by $\rho<0$ with expansion
\eqref{jetdef} and $\ell\ne0$, then $H_q\ge0$.

In particular, under the escape condition along $M$, the graph
function $h$ has a second-order expansion and the Levi form is
semipositive at almost every point of $M$.
\end{lemma}
\begin{proof}
If $H_q$ has a negative direction, center the coordinates at $q$,
take $\ell=-y$ and use $\zeta$ along that complex line.
A holomorphic shear removes the pure quadratic term. For some
$a>0$ and $t\ge0$ with $|\zeta|+t$ small,
\[
 \begin{aligned}
 \rho(\zeta,\ii t)
   &=-t-a|\zeta|^2+O(t|\zeta|+t^2)+o(|\zeta|^2+t^2)\\
   &\le-\tfrac12(t+a|\zeta|^2).
 \end{aligned}
\]
Fix small $s>0$. The discs $|\zeta|\le s$, $w=\ii t$ lie in
$\Omega$ for small $t>0$, and their boundary circles stay in
a compact subset of $\Omega$ down to $t=0$.
For Yeung's negative plurisubharmonic exhaustion
$\psi$~\cite[Theorem~1]{Yeung03}, the submean inequality gives
\[
  (\psi\circ G)(0,\ii t)
   \le \sup_{|\zeta|=s}(\psi\circ G)(\zeta,\ii t)\le-c_0<0 .
\]
The left side tends to zero by the escape condition. Thus $H_q\ge0$.

For the graph, take a differentiability point $\xi$ of $h$
that is also an $L^m$ Lebesgue point of $D^2h$.
Apply \eqref{peano} with $p=m$ at the origin to
\[
 \delta\longmapsto h(\xi+\delta)-\tfrac12D^2h(\xi)[\delta,\delta].
\]
The supremum in \eqref{peano} tends to zero. This gives the
expansion at almost every $\xi$, and the first assertion applies
to $\rho=h-y$.
\end{proof}

Translate a point of expansion to $0$ and write
$Dh(0)(z,x)=\ell_0(z)+bx$ with $\ell_0$ real linear.
To preserve the graph we keep the slope $b$. Put $\omega=1+\ii b$
and choose a complex linear form $\ell$ with
$\im(\bar\omega\ell)=\ell_0$.
For $w_1=w-\ell(z)$ and $x_1=\re w_1$ we have on the graph
\[
 \im(\bar\omega w_1)=Q(z,\bar z)+\re P(z,x_1)+o(|z|^2+x_1^2),
\]
where $Q$ is Hermitian and $P$ is holomorphic homogeneous quadratic.
Since $w_1/\omega=x_1+O(|z|^2+x_1^2)$, the shear
\begin{equation}\label{shear}
              w'=w_1-\frac{\ii}{\bar\omega}P(z,w_1/\omega)
\end{equation}
removes $\re P$ to second order. Dropping primes, we obtain
\begin{equation}\label{jet}
              h(z,x)=bx+Q(z,\bar z)+o(|z|^2+x^2).
\end{equation}

Since $\partial_w w'(0)=1$ and $h$ is Lipschitz, on each
line of fixed $z$ near zero,
\[
       \tfrac12\le \partial_x\re w'(z,x+\ii h(z,x))\le\tfrac32
       \quad\text{almost everywhere}.
\]
Thus $(z,x)\mapsto(z,\re w')$ is locally bi-Lipschitz and the
holomorphic change preserves the upper side. Its differential and the inverse
differential belong to $W^{1,m}_{\loc}\cap L^\infty_{\loc}$ by
matrix inversion and bi-Lipschitz composition. The new graph
is in $W^{2,m}_{\loc}$, and the Levi form changes by congruence
and a positive factor.

The dilation $(z,x)\mapsto(sz,s^2x)$ in the normalized chart
gives thin boxes. In the original chart the linear part of
the change of coordinates at $q$ tilts these boxes by $\re\ell_q$,
where $\ell_q$ is the form $\ell$ chosen at $q$. Write
\[
 Q_s(q)=\{q+(\delta z,\delta x):|\delta z|<s,\
                     |\delta x-\re\ell_q(\delta z)|<s^2\}.
\]

\par\Needspace{8\baselineskip}
\begin{lemma}\label{boxes}
At almost every center the normalized graph \eqref{jet} satisfies
\begin{equation}\label{aniso}
 \avg_{B'_s}\big(|Dh-Dh(0)|^m+|D^2h-D^2h(0)|^m\big)\longrightarrow0,
 \qquad B'_s=\{|z|<s,\ |x|<s^2\},
\end{equation}
where the derivatives at zero are the coefficients of \eqref{jet}.
\end{lemma}
\begin{proof}
Lemma~\ref{jetlemma} gives a countable cover of almost all
centers by bounded measurable sets $E$ on which
\[
 |h(q+\delta)-h(q)-Dh(q)\delta|\le C|\delta|^2
                  \qquad(q\in E,\ |\delta|<s_0).
\]
For centers at distance $s<s_0/2$ the affine approximations
differ by $O(s^2)$ on the midpoint ball of radius $s/2$, so their
gradients differ by $O(s)$. Thus $Dh$ and $q\mapsto\ell_q$
are Lipschitz on $E$.

For $p,q\in E$ and $t\le s$, suppose that $Q_t(p)$ meets
$Q_s(q)$. Then $|p-q|\le Cs$.
The change of tilt contributes at most
$s\|\ell_p-\ell_q\|\le Cs^2$ in the $x$ direction.
Hence $Q_t(p)\subset Q_{Cs}(q)$.

Since $|Q_s(q)|=c_m s^{2m}$, for $g\in L^1$ and $\lambda>0$ we get
\[
 \left|\left\{q\in E:\sup_{0<s<s_0}\avg_{Q_s(q)}|g|>\lambda\right\}\right|
                         \le C\|g\|_1/\lambda .
\]
Indeed, cover a compact subset by finitely many such boxes with
average above $\lambda$. Select disjoint boxes in decreasing order
of radius. Their fixed enlargements cover the subset.

By approximation, the boxes differentiate $L^1$ functions.
Apply this to $|D^2h-A|^m$ for a countable dense set of matrices
$A$, and similarly to $Dh$.

On the preimage of $B'_s$, the shear \eqref{shear} and the
local Lipschitz bound for its inverse give
\[
 |\delta x-\re\ell_q(\delta z)|
 \le s^2+C_q(|\delta z|+|\delta x|)^2\le C'_q s^2 .
\]
Thus the preimage lies in $Q_{C_qs}(q)$ with comparable volume.
The Jacobians of the change of variables and its inverse are
bounded, so the same mean convergence holds on the preimage.

The transformed gradient and the coefficients in the transformed
Hessian $A D^2h+B$ are bounded continuous functions of $(z,x,h,Dh)$.
They converge in $L^m$ mean to their values at $q$. Since
$|A(D^2h-D^2h(q))|\le C|D^2h-D^2h(q)|$, so does the Hessian.
\end{proof}

\topic{Anisotropic dilation}
Suppose the Levi form is degenerate almost everywhere on an
open piece of $M$. Choose a point of essential maximum rank
$r\le m-2$ satisfying Lemmas~\ref{jetlemma} and~\ref{boxes}.
In \eqref{jet}, $Q\ge0$ has rank $r$. Under the dilation
$(z,w)=(\eps Z,\eps^2 W)$, $W=X+\ii Y$, we have
\[
 H(Z,X)=\eps^{-2}h(\eps Z,\eps^2X)
       \longrightarrow H_0(Z,X)=bX+Q(Z,\bar Z)
\]
locally uniformly. Derivatives in $Z$ are real derivatives.

Fix $R>0$ and write $\Sigma_j=\{|Z|<R,\ j<X<j+1\}$, $j\in\mathbb Z$.
We call an $L^p$ bound polynomial if the norm on $\Sigma_j$
is at most $C(1+|j|)^C$ for $|j|\le2/\eps$, uniformly in
$j,\eps$. Put
\[
 \begin{aligned}
 \mathcal H&=1+|H_{ZZ}|+\eps^{-1}|H_{ZX}|+\eps^{-2}|H_{XX}|,\\
 \Lambda&=1+|H_Z|+\eps^{-1}|H_X-b|.
 \end{aligned}
\]

\begin{lemma}\label{scale}
The functions $\mathcal H$ and $\Lambda$ have polynomial bounds
in $L^m$ and $L^{2m}$, respectively. On fixed boxes,
\begin{equation}\label{conv}
 \begin{aligned}
  (H_{ZZ},\eps^{-1}H_{ZX},\eps^{-2}H_{XX})
          &\to(Q_{ZZ},0,0)&&\text{in }L^m,\\
  (H_Z,\eps^{-1}(H_X-b))&\to(Q_Z,0)&&\text{in }L^{2m}.
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
The first triple in \eqref{conv} equals the original second
derivatives at $(\eps Z,\eps^2X)$. For
$s=C\eps\sqrt{1+|j|}$ the image of $\Sigma_j$ lies in $B'_s$,
with volume ratio $O((1+|j|)^m)$. Since $s\to0$ uniformly,
\eqref{aniso} gives both Hessian assertions.

For the gradient put $y_s=(sZ,s^2X)$ on $B'_1$ and set
\[
 R_s=Dh(y_s)-Dh(0)-D^2h(0)y_s,\qquad
 m_s=\avg_{B'_1} R_s .
\]
By \eqref{aniso}, $\|\nabla R_s\|_m=o(s)$ and $m_s\to0$.
Poincar\'e's inequality and the fixed volume ratio of successive
boxes give
\[
      \|R_s-m_s\|_m+|m_s-m_{s/2}|=o(s).
\]
Telescoping gives
$|m_s|\le2s\sup_{0<t\le s}|m_t-m_{t/2}|/t=o(s)$.
Hence $\|R_s\|_m=o(s)$.

The $x$ row of $D^2h(0)$ vanishes, so
\[
 \eps^{-1}R_\eps=(H_Z-Q_Z,\ \eps^{-1}(H_X-b)).
\]
The box comparison above gives polynomial $L^m$ bounds and
convergence to zero on fixed boxes. The first line of
\eqref{conv} gives the same for the first derivatives.
Now use $W^{1,m}\hookrightarrow L^{2m}$ on the slabs in
dimension $2m-1$~\cite[Chapter~4]{AF}.
\end{proof}

Use $\theta,\alpha,T$ for the forms of $H$ in \eqref{T},
and $\theta_0,T_0$ for those of $H_0$. Both $d$ and $\nabla$
act in $(Z,X)$. The coefficients of $\theta-dX$ are linear
in $H_Z$ with smooth dependence on $H_X$.
Since $|H_X|+\eps|H_Z|\le C$,
\[
 |D_Z\theta|\le C\big(|H_{ZZ}|+\eps^{-1}|H_{ZX}|\big),\qquad
 |\partial_X\theta|\le C\big(|H_{ZX}|+\eps^{-1}|H_{XX}|\big).
\]
Thus
\begin{equation}\label{formbound}
 |\theta|\le C\Lambda,\qquad |d\theta|\le C\mathcal H,\qquad
 |\alpha|\le C\eps\mathcal H .
\end{equation}
On fixed boxes the mixed terms satisfy, by \eqref{conv},
\[
 \begin{aligned}
 \eps^{-1}\|\alpha\|_m
 &\le C\big(\|\eps^{-1}H_{ZX}\|_m+
       \|\eps H_Z\|_\infty\|\eps^{-2}H_{XX}\|_m\big)=o(1),\\
 \|H_Z H_{ZX}\|_m
 &\le\|\eps H_Z\|_\infty\|\eps^{-1}H_{ZX}\|_m=o(1).
 \end{aligned}
\]
Hence $\theta\to\theta_0$ in $L^{2m}$ and $d\theta\to d\theta_0$
in $L^m$. H\"older's inequality in \eqref{T} and \eqref{dT} gives
\begin{equation}\label{small}
       T\to T_0\ \text{in }L^1,\qquad
       \|\alpha\|_m+\|dT\|_1=o(\eps).
\end{equation}
For $dT$ the reciprocal exponents sum to $(r+3/2)/m<1$.

For $|Z|<R$, $|X|\le1/\eps$ and $0<v\le1/\eps$, put
\[
 \iota_v(Z,X)=(Z,X+\ii H(Z,X)+\ii v),\qquad f_v=f\circ\iota_v ,
\]
where $f$ is holomorphic on the inner side of the scaled graph
and $|f|\le1$. By \eqref{jet}, $|H|\le C(1+|X|)$ in this range.
Fixed enlargements of the slabs remain in the scaled chart.

\begin{lemma}\label{direction}
There exists $K\ge1$ independent of $f$, with polynomial $L^m$
bounds, such that almost everywhere
\begin{equation}\label{tang}
                  |df_v\wedge\theta|\le C\Lambda^2(1+\sqrt{K/v}).
\end{equation}
\end{lemma}
\begin{proof}
For $(2m-1)/2<p<m$ set
\[
 K=1+\sup_{0<s\le1}\left(\avg_{B_s(Z,X)}|D^2H|^p\right)^{1/p}.
\]
The $L^{m/p}$ maximal inequality and Lemma~\ref{scale}
on enlarged slabs give the polynomial bounds.

On a complex tangent line translated up by $v$, the linear term
vanishes. By \eqref{peano}, $H-Y\le-v+CK|\delta|^2$ for
$|\delta|\le1/2$. Thus the disc about $\iota_v(Z,X)$ of radius
$c_1\min(1,\sqrt{v/K})$ lies inside for small fixed $c_1>0$.

A unit $Z$-vector $\xi$ lifts to $\widetilde\xi=\xi-\theta(\xi)\partial_X$
of ambient length at most $C\Lambda$. Cauchy's estimate gives
\[
 |df_v(\widetilde\xi)|\le C\Lambda(1+\sqrt{K/v}).
\]
Since $df_v-\partial_X f_v\,\theta$ vanishes on $\partial_X$
and agrees with $df_v$ on the lifts, wedging with $\theta$
gives \eqref{tang}.
\end{proof}

\section{The rank of the Levi form}\label{sec:levi}

We now take $G:\Omega\to S$. To prove full Levi rank on a set
of positive measure, we transfer the boundary identity
\eqref{trace} to the interior. The Bers center varies with
the scale, so the radius in the following lemma must be uniform.

Total geodesy identifies the intrinsic path distance of $S$
with the restricted Teichm\"uller distance $d_\T$, so completeness
makes $S$ closed in $\T$. The Teichm\"uller disc through any
two distinct points of $S$ lies in $S$ by the identity theorem
applied to the joining segment~\cite[\S\S1 and~2.1]{LP}.

We normalize the Kobayashi metric by $\kappa_\D(0;1)=1$.
Teichm\"uller discs are isometric by Royden's
theorem~\cite{Roy}, in the finite-type form
of~\cite[Chapter~7, Theorem~2]{Gardiner}.

\begin{lemma}\label{localinv}
Let $L:S\to\Cplx^k$ be bounded and holomorphic. For each $P\in S$
there is a holomorphic $U_P:\delta\B^N\to\Cplx^k$ with
$\|U_P\|_\infty\le\|L\|_\infty$ and $U_P\circ B_P=L$ near $P$
on $S$. The radius $\delta>0$ is independent of $P$.
\end{lemma}
\begin{proof}
Project orthogonally onto $E=T_0B_P(S)$ by $\pi$.
For $Y\in S\setminus\{P\}$ take a Teichm\"uller disc
$u:\D\to B_P(S)$ with $u(0)=0$ and $u(t)=B_P(Y)$,
$t=\tanh d_\T(P,Y)$. Since $u$ is isometric in $B_P(\T)$,
\eqref{bers} gives $1\le|u'(0)|/c$. As $u'(0)\in E$ and
$|u|\le1$, Cauchy's estimates give
\[
 |\pi u(t)|\ge ct-\frac{t^2}{1-t}\ge ct/2
                         \qquad (0<t\le\tau=c/4).
\]
Set $\delta=c\tau/2$ and
\[
 V=\{B_P(Y):Y\in S,\ \tanh d_\T(P,Y)<\tau\},\qquad
 B=E\cap\delta\B^N .
\]
Since $|u(t)|\le t$ and $\tau<c$, closedness of $S$ gives
$V\Subset B_P(S)$. On $\partial V$ we have $|\pi|\ge\delta$,
so $\pi:V\cap\pi^{-1}(B)\to B$ is proper.

The fibers are finite as compact analytic subsets of $\Cplx^N$.
Each component maps onto $B$ by openness and properness.
Since $\pi^{-1}(0)\cap V=\{0\}$ and $d\pi_0|_E=I$, the map has
degree one and hence a holomorphic inverse $\sigma$.
Take $U_P=L\circ B_P^{-1}\circ\sigma\circ\pi$.
\end{proof}

\topic{The interior estimate}
Return to the dilation in Section~\ref{sec:scale} with $r\le m-2$.
Following~\cite[Lemma~4.3 and Proposition~4.4]{LZ}, we use
holomorphy in $W$ to write
\begin{equation}\label{normal}
 \mathcal P f_v=e\,\partial_X f_v,\qquad
 \mathcal P=\partial_v-\lambda\partial_X,\qquad
 \lambda=\frac{\ii}{1+\ii b},\qquad
 e=\frac{\ii}{1+\ii H_X}-\lambda .
\end{equation}
We have $|e|\le2$ and, by Lemma~\ref{scale},
\begin{equation}\label{e}
 |e|\le C\eps\Lambda,\qquad
 |de|\le C\eps\mathcal H,\qquad |\partial_X e|\le C\eps^2\mathcal H,
 \qquad \|e\|_{2m}=o(\eps)\ \text{on fixed boxes}.
\end{equation}

We test against one-forms $\varphi$ in $(Z,X)$ supported in a
fixed compact box in $v>0$. All norms below are in $(Z,X)$.
Assume that the weak derivatives satisfy
\begin{equation}\label{tests}
 \sup_v\big(\|\varphi\|_\infty+\|\nabla\varphi\|_{2m}
                   +\|\partial_X\nabla\varphi\|_m\big)\le C .
\end{equation}

For smooth $\varphi$ and any integer $\ell\ge1$ we solve
$\mathcal P\Psi=\varphi$ on $v\ge0$ with the same $Z$ support
bound and, on each $\Sigma_j$,
\begin{equation}\label{decay}
 \|\Psi\|_\infty+\|\nabla\Psi\|_{2m}+\|\partial_X\nabla\Psi\|_m
                \le C_\ell(1+|j|+v)^{-\ell}.
\end{equation}
Indeed, $\zeta=X+\lambda v$ gives
$\mathcal P=(\bar\lambda-\lambda)\partial_{\bar\zeta}$
with $\im\lambda>0$. Let $K_0$ be its Cauchy kernel in $(X,v)$.
Extend $\varphi$ by zero and set
\[
 \Psi=(\zeta+\ii)^{-\ell}\big[K_0*((\zeta+\ii)^\ell\varphi)\big].
\]
Inside the convolution, $Z,X$ derivatives fall on the weighted
data. On bounded $X$ intervals the kernel has $L^1$ norm
$O(1+|\log|v-v'||)$ near $v=v'$. Young's inequality in $X$
and integration in $v'$ therefore give the bounds in
\eqref{tests} for the convolution, uniformly on the slabs.
The outer weight and its derivatives give \eqref{decay} since
$|\zeta+\ii|\ge c_2(1+|X|+v)$.

To avoid third derivatives of $H$, write
$\gamma=\beta^{m-2-r}$. For $r\ge1$, $\partial_Xd\theta=d\alpha$
and \eqref{T} give
\begin{equation}\label{diffT}
 \partial_X T=(r+1)\alpha\wedge(d\theta)^r\wedge\gamma-r\,dB,
 \qquad B=\theta\wedge\alpha\wedge(d\theta)^{r-1}\wedge\gamma .
\end{equation}
For $r=0$ omit the $dB$ term. The identity holds in
distributions by $W^{1,m}$ approximation of $\theta$.

\begin{lemma}\label{parts}
Let $f$ be holomorphic as in Lemma~\ref{direction}, with
$|f|\le1$ and vertical trace satisfying \eqref{trace}.
Fix $R$, a sufficiently large integer
$\ell$ and the constant $C_\ell$ in \eqref{decay}. For smooth
one-forms $\Phi$ satisfying \eqref{decay} with support in
$|Z|<R$, $|X|<1/\eps$, $0\le v<1/\eps$, we have
\[
             \int_{v>0}d(f_vT)\wedge\mathcal P\Phi\,dv=o(\eps)
\]
uniformly in $f$ and $\Phi$.
\end{lemma}
\begin{proof}
By \eqref{tang},
$|df_v\wedge T|\le C\Lambda^2\mathcal H^r(1+\sqrt{K/v})$,
which is locally integrable up to $v=0$ by H\"older's inequality.
Since $T$ has odd degree and $d$ commutes with $\mathcal P$,
integration by parts gives
\begin{equation}\label{partsid}
 \begin{aligned}
 \int_{v>\delta}d(f_vT)\wedge\mathcal P\Phi\,dv
  &=-\int f_\delta T\wedge d\Phi(\cdot,\delta)\\
  &\quad-\int_{v>\delta}\mathcal P(f_vT)\wedge d\Phi\,dv .
 \end{aligned}
\end{equation}

\smallskip\noindent\emph{Boundary term.}
At fixed $\eps$, \eqref{trace} gives
\[
 -\int f_\delta T\wedge d\Phi(\cdot,\delta)
  \ \longrightarrow\ -\int f^*dT\wedge\Phi(\cdot,0)
                 \qquad(\delta\downarrow0).
\]
On each fixed slab the limit is $o(\eps)$ by \eqref{small}.
By \eqref{dT} and \eqref{formbound},
$|dT|/\eps\le C\Lambda\mathcal H^{r+1}$ has polynomial $L^1$
bounds. Thus \eqref{decay} makes the normalized tails summable.

\smallskip\noindent\emph{Interior term.}
Put $a=\lambda+e$. By \eqref{normal},
\[
 \mathcal P(f_vT)=\partial_X(e f_v T)-(\partial_X e)f_v T
                                   -a f_v\,\partial_XT .
\]
Integrating by parts in $X$ and using \eqref{diffT} gives,
over $v>\delta$ and omitting $dv$,
\[
 \begin{aligned}
 -\int\mathcal P(f_vT)\wedge d\Phi
 &=\int e f_vT\wedge\partial_Xd\Phi+
      \int(\partial_Xe)f_vT\wedge d\Phi\\
 &\quad+(r+1)\int a f_v\alpha\wedge(d\theta)^r\wedge\gamma\wedge d\Phi\\
 &\quad+r\int(f_v\,de+a\,df_v)\wedge B\wedge d\Phi .
 \end{aligned}
\]
The last line is absent for $r=0$. For $r\ge1$ we pair $df_v$
with the factor $\theta$ in $B$ by writing
\[
 -\int af_v\,dB\wedge d\Phi=\int d(af_v)\wedge B\wedge d\Phi .
\]

At fixed $\eps,\delta>0$, mollify $\theta,e$ with uniform
$L^\infty$ bounds. Since $\partial_X f_v$ is bounded on the
truncated support, the error in \eqref{normal} vanishes in the
limit. The final products converge in $L^1$ by $W^{1,m}$
approximation.

\par\Needspace{10\baselineskip}
\smallskip\noindent\emph{The limiting estimate.}
By \eqref{formbound}, \eqref{e}, \eqref{decay} and \eqref{tang},
each integral over $\Sigma_j$ is bounded by the indicated factor
times
\[
       C_\ell(1+|j|)^C(1+|j|+v)^{-\ell}(1+v^{-1/2}).
\]
Here $p_i$ are the H\"older exponents. Omit the last two rows
if $r=0$ and read $\mathcal H^{r-1}=1$ if $r=1$.
\[
 \renewcommand{\arraystretch}{1.28}
 \begin{array}{l@{\qquad}c@{\qquad}c}
  \textnormal{Integrand}&\textnormal{Factor}&m\sum_i 1/p_i\\ \hline
  |e|\,|T|\,|\partial_Xd\Phi| &\|e\|_{2m}&r+2\\
  |\partial_X e|\,|T|\,|d\Phi| &\eps^2&r+2\\
  |\alpha|\,\mathcal H^r |d\Phi| &\|\alpha\|_m&r+3/2\\
  |de|\,|\theta|\,|\alpha|\,\mathcal H^{r-1}|d\Phi| &\eps^2&r+2\\
  |df_v\wedge\theta|\,|\alpha|\,\mathcal H^{r-1}|d\Phi|
                                      &\|\alpha\|_m&r+2
 \end{array}
\]
For $r\ge1$, \eqref{tang} contributes $\Lambda^2$ in $L^m$
and $K^{1/2}$ in $L^{2m}$ to the last row. Hence
\[
 \sum_i\frac1{p_i}
   =\frac{1+1/2+1+(r-1)+1/2}{m}
   =\frac{r+2}{m}\le1 ,
\]
with equality at $r=m-2$. On fixed slabs the first row uses
$\|e\|_{2m}=o(\eps)$ and the third and fifth use
$\|\alpha\|_m=o(\eps)$. For $m=2$ only the first three rows occur.

In \eqref{partsid} first let $\delta\downarrow0$ at fixed $\eps$,
using local integrability of $v^{-1/2}$. After division by $\eps$
the factors tend to zero on fixed slabs with polynomial growth
in $|j|$. For $\ell$ larger than the growth exponent plus two,
dominated convergence in $j,v$ gives the uniform $o(1)$ bound.
\end{proof}

\begin{proposition}\label{transfer}
Let $f$ be holomorphic on the inner side of the scaled graph,
with $|f|\le1$ and vertical trace satisfying \eqref{trace}.
For tests $\varphi$ with fixed support bound and constant
in \eqref{tests}, we have uniformly in $f$ and $\varphi$
\begin{equation}\label{transferout}
               \int_{v>0}df_v\wedge T\wedge\varphi\,dv=o(\eps).
\end{equation}
\end{proposition}
\begin{proof}
By \eqref{small} we may replace $df_v\wedge T$ by $d(f_vT)$
up to $o(\eps)$. Mollifying on a slightly larger box at fixed
$\eps$ reduces the proof to smooth tests with the same bounds.

Choose $\eta\in C^\infty_c((-1,1)^2)$ equal to one on
$[-1/2,1/2]^2$. Take $\Psi$ in \eqref{decay} with exponent
$\ell+1$ and put
\[
 \eta_\eps(X,v)=\eta(\eps X,\eps v),\qquad
 \Phi=\eta_\eps\Psi,\qquad \mathcal E=(\mathcal P\eta_\eps)\Psi .
\]
Then $\Phi$ satisfies \eqref{decay} with exponent $\ell$, and
$\mathcal P\Phi=\varphi+\mathcal E$ for small $\eps$.
On $\operatorname{supp}\mathcal E$ in $\Sigma_j$ we have
$1+|j|+v\ge1/(2\eps)$. Differentiating the cutoff gives one
factor of $\eps$, and the extra power in \eqref{decay} gives another.
Hence
\[
 \|d\mathcal E\|_{L^{2m}(\Sigma_j)}
             \le C_\ell\eps^2(1+|j|+v)^{-\ell}.
\]
By Lemma~\ref{scale}, $|T|\le C\Lambda\mathcal H^r$ has polynomial
$L^{2m/(2m-1)}$ bounds. Integrating by parts in $(Z,X)$ and
summing over the slabs gives, for large $\ell$,
\[
 \left|\int_{v>0}d(f_vT)\wedge\mathcal E\,dv\right|
       \le\int_{v>0}|T|\,|d\mathcal E|\,dZ\,dX\,dv=O(\eps^2).
\]
Lemma~\ref{parts} applied to $\Phi$ now gives \eqref{transferout}.
\end{proof}

\par\Needspace{11\baselineskip}
We now use Lemma~\ref{localinv} to pass from the estimate
\eqref{transferout} for Bers coordinates to a holomorphic map
that extends across the boundary. Its differential at a boundary
point will detect any null direction in the scaled limit.

\begin{theorem}[Full Levi rank on Sobolev boundary patches]\label{rank}
Let $M$ be a Lipschitz $W^{2,m}_{\loc}$ boundary graph of a domain
$\Omega\subset\Cplx^m$, $m\ge2$. Let $G:\Omega\to S$ be holomorphic
and leave every compact subset of $\T$ at each point of $M$.
Suppose that for some bounded holomorphic $L:S\to\Cplx^k$,
the map $g=L\circ G$ extends holomorphically across $M$ and has
rank $m$ somewhere in $\Omega$.

Then the Levi form is positive definite on a set of positive
surface measure in every nonempty relatively open subset of $M$.
\end{theorem}
\begin{proof}
Suppose the positive definite locus has measure zero on a
nonempty open patch. By Lemma~\ref{jetlemma} the Levi form is
semipositive and degenerate almost everywhere there.

Choose an $m\times m$ minor of $Dg$ that is nonzero somewhere
in $\Omega$. It cannot vanish on the entire patch, since the
identity theorem on each vertical line would force it to vanish
on an open subset of $\Omega$. Shrink the patch so that $Dg$
has rank $m$ throughout.

Choose a point where the Levi form has its essential maximum
rank $r\le m-2$ and Lemmas~\ref{jetlemma} and~\ref{boxes} hold.
Let $\Gamma$ be the inverse of the normalizing chart. Set
\[
 \Gamma_\eps(Z,W)=\Gamma(\eps Z,\eps^2W),\qquad
 P_\eps=G(\Gamma_\eps(0,\ii)),\qquad
 F_\eps=B_{P_\eps}\circ G\circ\Gamma_\eps .
\]
Fix a sufficiently small $\eps>0$. Apply Proposition~\ref{tr} to
$G\circ\Gamma_\eps$ in the scaled chart with center $P_\eps$.
The Lipschitz constant may depend on $\eps$. We use only
\eqref{trace} for the components of $F_\eps$ in these coordinates.

Local uniform convergence $H\to H_0$ puts a fixed ball about
$(0,\ii)$ inside the scaled domain. Since $F_\eps(0,\ii)=0$,
Schwarz's lemma gives $|F_\eps|<\delta/2$ on a smaller fixed ball.
On this ball, Lemma~\ref{localinv} and the identity theorem give
\begin{equation}\label{inverse}
  g\circ\Gamma_\eps=U_{P_\eps}\circ F_\eps,\qquad
  J_\eps=(DU_{P_\eps})\circ F_\eps .
\end{equation}
On a smaller ball, Cauchy's estimates bound $J_\eps$ and its
first two derivatives uniformly.

Let $\psi$ be a smooth one-form supported in a fixed box about
$(Z,X,v)=(0,0,1)$ mapped into this ball by $\iota_v$.
For each entry $\varphi$ of $(J_\eps\circ\iota_v)\psi$,
\[
 |\nabla\varphi|\le C\Lambda,\qquad
 |\partial_X\nabla\varphi|\le C(\Lambda^2+|H_{ZX}|+|H_{XX}|).
\]
Thus Lemma~\ref{scale} gives \eqref{tests}. The chain rule
in \eqref{inverse} and Proposition~\ref{transfer} give
\[
   \int_{v>0}d(g\circ\Gamma_\eps\circ\iota_v)
                        \wedge T\wedge\psi\,dv=o(\eps).
\]

The map $A=D(g\circ\Gamma)(0)$ has rank $m$. On the support of $\psi$,
\[
 \eps^{-1}d(g\circ\Gamma_\eps\circ\iota_v)
          =A(dZ,0)+O(\eps\Lambda).
\]
After wedging with $T$, the error is
$O(\eps\Lambda^2\mathcal H^r)$ in absolute value. Its $L^1$ norm
is $O(\eps)$ by Lemma~\ref{scale}, since $(r+1)/m<1$.
Divide the integral by $\eps$, use \eqref{small} and apply
a left inverse of $A$. We obtain
\[
        \int_{v>0}dZ\wedge T_0\wedge\psi\,dv=0 .
\]

Diagonalize $Q$ and take a null coordinate $Z_j$.
In $dZ_j\wedge T_0\wedge d\bar Z_j$, $\theta_0$ supplies $dX$,
$(d\theta_0)^r$ uses all positive directions and $\beta^{m-2-r}$
the other null directions. The form is a nonzero constant
multiple of volume. Taking $\psi=\chi\,d\bar Z_j$ with
$\chi\ge0$ of positive integral contradicts the vanishing above.
Thus the positive definite locus has positive measure on every
nonempty open patch.
\end{proof}

\par\Needspace{8\baselineskip}
In a boundary chart $\Phi$ of a bounded realization $L:S\to D$,
take $G=L^{-1}\circ\Phi^{-1}$ in Theorem~\ref{rank}. Closedness
of $S$ in $\T$ gives escape, and $L\circ G=\Phi^{-1}$ has full rank.

More generally, let $\iota:\B^m\to\Cplx^n$ be a holomorphic
embedding, $m\ge2$. On each component of $\iota^{-1}(D)$ take
$G=L^{-1}\circ\iota$. The same rank conclusion holds on every
Lipschitz $W^{2,m}_{\loc}$ boundary patch inside $\B^m$.
For $C^2$ sections see~\cite[Corollary~6.7]{LZ}.
The metric argument below requires more, since a section need
not inherit the Kobayashi metric of $D$.

\section{Boundary regularity and the Kobayashi metric}\label{sec:proofs}

If $H_q>0$, one can approach $q$ along a curve on which the
rescaled Kobayashi norms have a Euclidean limit. We exclude
this limit for every bounded realization of $S$.

\begin{lemma}\label{ball}
Let $D\subset\Cplx^n$ be a bounded domain given near
$q\in\partial D$ by $\rho<0$ with expansion \eqref{jetdef} and
$\ell\ne0$. If $H_q$ is positive definite, there are $p_t\in D$
tending to $q$ and complex linear isomorphisms
$A_t:\Cplx^n\to T_{p_t}D$ such that
\begin{equation}\label{metric}
  \sup_{|V|=1}\big|\kappa_D(p_t;A_tV)-1\big|\longrightarrow0
                                      \qquad(t\downarrow0).
\end{equation}
\end{lemma}
\begin{proof}
Choose complex linear coordinates centered at $q$ with $\ell=-y$
and $H_q(z)=|z|^2$. On $y=0$ write the quadratic term as
$|z|^2+x^2+\re P(z,x)$ with $P$ holomorphic and homogeneous
of degree two. Replacing $w$ by $w-\ii P(z,w)$ gives
\[
 \rho=-y+|z|^2+x^2+o\bigl(|z|^2+x^2+|y|\bigr).
\]
Fix $0<r<1$ and choose $\eta>0$ with $(1-\eta)/(1+\eta)>r^2$.
On $D\cap U$ for some neighborhood $U$ of $q$,
$y+\eta|y|>(1-\eta)(|z|^2+x^2)$. Hence $y>r^2(|z|^2+x^2)$
there, with the weak inequality on $\overline D\cap U$.

Put $p_t=(0,\ii t)$ and
\[
  F_t(z,w)=\left(\frac{2\sqrt t\,z}{w+\ii t},
                      \frac{w-\ii t}{w+\ii t}\right).
\]
For small $t$ we have
\begin{equation}\label{squeeze}
            r\B^n\subset F_t(D\cap U)\subset r^{-1}\B^n .
\end{equation}
Indeed $F_t(\sqrt t Z,tW)$ maps $\{\im W>|Z|^2\}$ biholomorphically
onto $\B^n$. The first inclusion follows by uniform convergence of
$t^{-1}\rho(\sqrt t Z,tW)$ to $|Z|^2-\im W$ on the compact
preimage of $\overline{r\B^n}$. For the second use
\[
        4tr^2|z|^2< 4ty=|w+\ii t|^2-|w-\ii t|^2 .
\]

For small $t$, every holomorphic disc in $D$ centered at $p_t$
maps $r\D$ into $U$. Otherwise Montel's theorem~\cite[p.~35]{ABR}
in the original coordinates gives a limit disc in $\overline D$
through $q$. Near the center, $y$ is harmonic, nonnegative and
zero at the center, hence identically zero. The support inequality
forces the disc to be constant, contradicting uniform convergence
on $\overline{r\D}$.

Set $A_t=d(F_t^{-1})_0$ in the original coordinates. If
$u:\D\to D$ satisfies $u(0)=p_t$ and $u'(0)=aA_tV$, $|V|=1$,
then $rF_t\circ u:r\D\to\B^n$ gives $|a|\le r^{-2}$ by Schwarz's
lemma. Conversely, $\zeta\mapsto F_t^{-1}(r\zeta V)$ is a disc
in $D$ by \eqref{squeeze}. Hence
\[
        r^2\le\kappa_D(p_t;A_tV)\le r^{-1},\qquad |V|=1 .
\]
Since $A_t$ is independent of $r$, these bounds give \eqref{metric}
as $t\downarrow0$ and then $r\uparrow1$.
\end{proof}

Fix a biholomorphism $G:D\to S$ and write $X=G(x)$.
Each tangent direction of $S$ lies in a Teichm\"uller disc
in $S$~\cite[proof of Proposition~2.2]{BS}. By contraction along
$\D\to S\to\T$, we may identify $(T_xD,\kappa_D)$ with $T_XS$
in the restricted Teichm\"uller norm via $dG_x$.

\par\Needspace{9\baselineskip}
Let $Q_XS\subset Q(X)$ be the fiber of the geodesic bundle.
By Benirschke and Serv\'an~\cite[Proposition~3.1 and
Corollary~3.2]{BS}, restriction is a surjective complex linear isometry
\[
       R_X:Q_XS\longrightarrow T_X^*S,\qquad u\longmapsto u|_{T_XS}.
\]
For any complex linear isomorphism $A:(T_xD,\kappa_D)\to\ell_2^n$,
restrict $R_X^{-1}A^*$ to a complex two-plane in $(\ell_2^n)^*$.
Its image lies in $Q(X)$ and its distortion is at most that of $A$.
By Theorem~\ref{planes}, proved in Section~\ref{sec:geometry},
\begin{equation}\label{distortion}
                 \|A\|\,\|A^{-1}\|\ge1+\delta_{g,p}.
\end{equation}
Consequently $H_q$ cannot be positive definite at any point of
expansion \eqref{jetdef}. Otherwise Lemma~\ref{ball} would give
$\|A_t^{-1}\|\,\|A_t\|\to1$, contrary to \eqref{distortion}.

\par\Needspace{6\baselineskip}
\begin{proof}[Proof of Theorem~\ref{main}]
Suppose a Lipschitz $W^{2,n}_{\loc}$ patch exists in a chart
$\Phi$. By Theorem~\ref{rank} its Levi form is positive definite
on a set of positive measure. By Lemma~\ref{jetlemma} we may
choose $q\in\partial D$ so that at $\Phi(q)$ the graph has a
second-order expansion and positive definite Levi form.
The pullback $(h-y)\circ\Phi$ then has $H_q>0$, contrary to
the metric obstruction above.
\end{proof}

\par\Needspace{5\baselineskip}
\begin{proof}[Proof of Theorem~\ref{peak}]
Since $S$ is closed in $\T$, $G$ satisfies the escape condition
at $q$. Lemma~\ref{jetlemma} gives $H_q\ge0$. Positive definiteness
is excluded by \eqref{distortion} and Lemma~\ref{ball}.
Thus $H_q$ is singular on the $(n-1)$-dimensional complex tangent
space, so its rank is at most $n-2$. For $n=2$ this gives $H_q=0$.
\end{proof}

\par\Needspace{6\baselineskip}
\begin{proof}[Proof of Corollary~\ref{generic}]
For each direction $[a]$ let $\Delta_{V_a}$ be the Laplacian
along $V_a=\ker a\times\R$. Let $O_a$ be the largest open subset
of $U$ on which $\Delta_{V_a}h\in L^n_{\loc}$.

If $[a]\ne[b]$, then $V_a+V_b=\R^{2n-1}$. Hence
$\Delta_{V_a}+\Delta_{V_b}$ is elliptic. On $O_a\cap O_b$,
interior regularity~\cite[Chapter~9]{GT} applied to mollifications
gives $h\in W^{2,n}_{\loc}$. Theorem~\ref{main} forces
$O_a\cap O_b=\varnothing$. Thus only countably many $O_a$ are
nonempty, since $U$ has a countable basis.

Fix $[a]$ with $O_a=\varnothing$. Normalize $a$ to have norm one
and use orthonormal coordinates $(\zeta,s)$ with $\zeta=a(z)$
and $s\in V_a$. Choose a countable basis of product balls
$B\times V\Subset U$. For $j\in\mathbb N$ let $E_j(B,V)$ consist
of the $\zeta\in B$ such that
\[
 \left|\int_V h(\zeta,s)\Delta_s\eta(s)\,ds\right|
 \le j\|\eta\|_{L^{n'}(V)}
 \quad(\eta\in C_c^\infty(V)),\qquad n'=\frac{n}{n-1}.
\]
Continuity of $h$ makes $E_j(B,V)$ closed in $B$.

If $E_j(B,V)$ contained a ball $B'$, applying this estimate to
$\phi(\zeta,\cdot)$ and integrating in $\zeta$ would give
\[
 \left|\int_{B'\times V}h\,\Delta_s\phi\right|
 \le j|B'|^{1/n}\|\phi\|_{L^{n'}(B'\times V)}
 \qquad(\phi\in C_c^\infty(B'\times V)).
\]
By duality $\Delta_{V_a}h\in L^n(B'\times V)$, contradicting
$O_a=\varnothing$. Hence $E_j(B,V)$ is nowhere dense in $U_a$,
since its closure adds at most points of $\partial B$.

The complement of $\bigcup_{B,V,j}E_j(B,V)$ is residual in $U_a$.
A $W^{2,n}_{\loc}$ patch on a slice would put its parameter
in some $E_j(B,V)$ by restricting to a smaller product ball.
A $C^{1,1}$ patch would do the same, since its bi-Lipschitz graph
projection has a local $C^{1,1}$ inverse.
\end{proof}

\par\Needspace{11\baselineskip}
\section{Cotangent geometry and the squeezing function}\label{sec:geometry}

The metric obstruction \eqref{distortion} rests on the uniform
separation of complex two-planes in $Q(X)$ from $\ell_2^2$.
We prove this separation first, then use the full cotangent
space of $S$ to estimate the squeezing function.

\begin{proof}[Proof of Theorem~\ref{planes}]
If the distances in \eqref{gap} have infimum one for a fixed
$(g,p)$, rescaling gives complex linear maps
$J_j:\ell_2^2\to Q(X_j)$, $X_j\in\T_{g,p}$, with
\[
             |a|\le\|J_j a\|_1\le(1+1/j)|a|
             \qquad(a\in\Cplx^2).
\]
Normalize the columns to unit vectors $u_j,v_j$.
As in Gekhtman and Greenfield~\cite[\S\S2.3--2.5]{GG}
and Liu and Pu~\cite[proof of Lemma~7.3]{LP}, put
$f_j=u_j/v_j$ and $\mu_j=(f_j)_*|v_j|$. The original column
norms tend to one, so
\[
 \int |z-w|\,d\mu_j(z)=\|u_j-wv_j\|_1
    \longrightarrow\sqrt{1+|w|^2}\qquad(w\in\Cplx).
\]

Since $\int|z|\,d\mu_j=1$, the probability measures $\mu_j$
are tight. Pass to a weak limit $\mu$ and put
$b=\int|z|\,d\mu\le1$. Testing against the bounded continuous
function $|z-w|-|z|$ gives
\[
  \int |z-w|\,d\mu(z)=\sqrt{1+|w|^2}-1+b .
\]
Averaging at $w=\pm R$ gives $R\le\sqrt{1+R^2}-1+b$.
Letting $R\to\infty$ shows that $b=1$.

The probability measure
$d\mu_0=\tfrac{3}{2\pi}(1+|z|^2)^{-5/2}\,dA$ has first absolute
moment one by polar integration. Substituting $z=(s+w)/(1-\bar w s)$
gives
\[
 \int |z-w|\,d\mu_0(z)
   =\sqrt{1+|w|^2}\int|s|\,d\mu_0(s)
   =\int |z-w|\,d\mu(z).
\]
Taking $w=-1/\lambda$ shows that the two measures integrate
$|1+\lambda z|$ equally for every $\lambda\ne0$.
Rudin's equimeasurability theorem~\cite[Theorem~1]{Rudin} at
exponent one therefore gives $\mu=\mu_0$.

The fixed topology rules out this limit. On the compactification
of $X_j$, the independent sections $u_j,v_j$ of $K^2(P_j)$,
with $P_j$ the puncture divisor, give a nonconstant ratio of
degree $d_j\le4g-4+p$ after cancellation. By Riemann--Hurwitz
the number of critical values and puncture images is at most
\[
               2d_j+2g-2+p\le10g-10+3p .
\]
Pass to a subsequence on which these values converge on the
sphere, padding the lists with $\infty$ if necessary.

Choose a disc $B\Subset\{|z|^2<2/5\}$ whose closure avoids the
limiting values. For large $j$ every inverse branch $\sigma$ of
$f_j$ over $B$ avoids the punctures. Writing
$\sigma^*v_j=\phi_\sigma\,dz^2$, we see that
$d\mu_j/dA=\sum_\sigma|\phi_\sigma|$ is subharmonic on $B$.
But
\[
 \Delta(1+|z|^2)^{-5/2}
      =5(5|z|^2-2)(1+|z|^2)^{-9/2}<0\quad\text{on }B .
\]
For any nonzero $\chi\in C_c^\infty(B)$ with $\chi\ge0$, weak
convergence now gives
\[
       0>\int\Delta\chi\,d\mu_0
         =\lim_j\int\Delta\chi\,d\mu_j\ge0 .
\]
This contradiction proves \eqref{gap} uniformly in $X$ and $E$
for the fixed type $(g,p)$.
\end{proof}

\par\Needspace{9\baselineskip}
Theorem~\ref{planes} gives a bound for each fixed topological type.
To see how the distortion grows with $n$, we use all $n$
cotangent directions. The factor $nc_n$ below is the projection
constant of complex $\ell_2^n$~\cite[(6)]{DGM}.

\begin{lemma}\label{dimension}
Let $D$ be as in Theorem~\ref{main}. For every $x\in D$,
\[
 d_{\mathrm{BM},\Cplx}\big((T_xD,\kappa_D),\ell_2^n\big)
 \ge\frac{nc_n}{3},
 \qquad c_n=\frac{\sqrt\pi\,\Gamma(n)}{2\Gamma(n+1/2)}.
\]
\end{lemma}
\begin{proof}
Identify $T_xD$ with $T_XS$, $X=G(x)$. The Teichm\"uller
projection $\pi_X$ from the open Beltrami unit ball on $X$
to $\T$ has differential at zero equal to the quotient map
onto $T_X\T$~\cite[\S2]{BS}.

For the centered Bers embedding $\beta_X$ and the balls $B_r$
in the Bers norm, McMullen~\cite[Theorem~2.2]{McM} gives
\begin{equation}\label{bersnorm}
       \beta_X(X)=0,\qquad B_{1/2}\subset\beta_X(\T)\subset B_{3/2}.
\end{equation}
The Ahlfors--Weill section $\sigma_X$~\cite[\S3.1, Theorem~3.2]{GSurvey}
maps $B_{1/2}$ holomorphically into the Beltrami unit ball,
with $\sigma_X(0)=0$ and $\pi_X\circ\sigma_X=\beta_X^{-1}$.

Schwarz's lemma on complex lines and Teichm\"uller discs gives
$\|d\sigma_X(0)\|\le2$ and $\|d\beta_X(X)\|\le3/2$, respectively.
Differentiating $\pi_X\circ\sigma_X\circ\beta_X=\mathrm{id}$ at $X$ gives
\[
 L_X=d\sigma_X(0)\,d\beta_X(X),\qquad
 d\pi_X(0)L_X=I,\qquad \|L_X\|\le3 .
\]

Let $A:T_XS\to\ell_2^n$ be a complex linear isomorphism.
For the standard basis and its dual put
\[
       \nu_k=L_X A^{-1}e_k,\qquad q_k=R_X^{-1}A^*e_k^* .
\]
Then $\int_X\nu_j q_k=e_k^*(AA^{-1}e_j)=\delta_{jk}$.
For each unit vector $a\in\Cplx^n$ we have
$\|\sum a_k\nu_k\|_\infty\le3\|A^{-1}\|$.
Applying this bound on a countable dense subset of the sphere gives
\[
 \left(\sum_{k=1}^n|\nu_k|^2\right)^{1/2}
   =\sup_{|a|=1}\left|\sum_{k=1}^n a_k\nu_k\right|
   \le3\|A^{-1}\|\quad\text{almost everywhere}.
\]
The trace identity therefore yields
\[
 n=\left|\int_X\sum_{k=1}^n\nu_kq_k\right|
       \le 3\|A^{-1}\|\int_X\left(\sum_{k=1}^n|q_k|^2\right)^{1/2}.
\]

For $a$ uniform on the unit sphere in $\Cplx^n$, $|a_1|^2$ has
density $(n-1)(1-t)^{n-2}$ on $(0,1)$, so $\mathbb E|a_1|=c_n$.
By unitary invariance and the isometry $R_X$,
\[
 c_n\int_X\left(\sum_{k=1}^n|q_k|^2\right)^{1/2}
   =\mathbb E\left\|\sum_{k=1}^n a_kq_k\right\|_1
   \le\|A\|.
\]
Combining the two estimates gives $\|A\|\,\|A^{-1}\|\ge nc_n/3$
for every $A$, as asserted.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{sqbound}]
Let $f:D\to\B^n$ be a holomorphic embedding with $f(x)=0$ and
$r\B^n\subset f(D)$. Contraction for $f$ and $f^{-1}|_{r\B^n}$,
together with \eqref{distortion} and Lemma~\ref{dimension}, gives
\[
 \max\{1+\delta_{g,p},nc_n/3\}
 \le \|df_x\|\,\|(df_x)^{-1}\|\le1/r .
\]
Taking the supremum over admissible radii yields
\[
 s_D(x)\le\min\{(1+\delta_{g,p})^{-1},3/(nc_n)\}.
\]
Log-convexity gives $\Gamma(n+1/2)\le\sqrt n\,\Gamma(n)$,
so $3/(nc_n)\le6/\sqrt{\pi n}$ as claimed.

\par\Needspace{14\baselineskip}
For the lower bound suppose $S=\T$. Let $X=G(x)$ and let $K$
be the closed Bers unit ball at $X$. Its unique inscribed
ellipsoid of maximal volume
is invariant under multiplication by phases, so a complex linear
change of coordinates takes it to $\overline{\B^n}$.
By John's theorem~\cite[Theorem~3.1]{Ball} there are contact
points $u_j$ and weights $t_j>0$ with
\[
 |v|^2=\sum_j t_j(\re\langle v,u_j\rangle)^2,\qquad
                   \sum_j t_j=2n .
\]
For $v\in K$, the supporting hyperplanes at $u_j$ and phase
invariance give $|\langle v,u_j\rangle|\le1$. Adding the identities
for $v$ and $\ii v$ gives $2|v|^2=\sum_j t_j|\langle v,u_j\rangle|^2
\le2n$. Thus $\overline{\B^n}\subset K\subset\sqrt n\,\overline{\B^n}$.

In these coordinates \eqref{bersnorm} gives the centered embedding
\[
 f=\frac{2}{3\sqrt n}\,\beta_X\circ G,\qquad
 f(x)=0,\qquad
 \frac{1}{3\sqrt n}\B^n\subset f(D)\subset\B^n.
\]
Hence $s_D(x)\ge1/(3\sqrt n)$.
\end{proof}

\par\Needspace{10\baselineskip}
\smallskip
\noindent\emph{Remark.}
There is an absolute constant $s_*<1$ such that $s_D(x)\le s_*$
for all $D$ in Theorem~\ref{main} and all $x\in D$.
For $n\ge12$, Corollary~\ref{sqbound} gives
$s_D(x)\le6/\sqrt{12\pi}<1$.

For $3\le n\le11$, Jia~\cite[Theorem~1.1]{Jia} shows that $S$
is biholomorphic to a Teichm\"uller space of dimension $n$.
Only finitely many types occur. For $n=2$, Liu and
Pu~\cite[Theorem~1.1]{LP} give five biholomorphism classes
(see also Apisa and Jia~\cite[Corollary~1.6]{AJ}).
Choose one model in each class. By biholomorphic invariance,
the maximum of their bounds $(1+\delta_{g,p})^{-1}$ and
$6/\sqrt{12\pi}$ gives the required $s_*<1$.

\medskip
\noindent\textbf{Use of artificial intelligence.}
We used OpenAI Codex to help check the arguments, edit the
manuscript and verify references. We take full responsibility
for the contents of this paper.

\Needspace*{6\baselineskip}

\par\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textsc{Kefeng Liu}\\
Mathematical Sciences Research Center, Chongqing University of Technology,\\
Chongqing 400054, China\\
\href{mailto:kefengliu@cqut.edu.cn}{\texttt{kefengliu@cqut.edu.cn}}
\par\bigskip
\textsc{Liangdi Zhang}\\
Mathematical Sciences Research Center, Chongqing University of Technology,\\
Chongqing 400054, China\\
\href{mailto:ldzhang91@163.com}{\texttt{ldzhang91@163.com}}
\end{minipage}
\end{document}